\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\DeclareFontFamily{T1}{lmtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{lmtt}{m}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sl}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sc}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{sl}{<-> s*[0.82] ec-lmtt10}{}
\usepackage[british]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\renewcommand{\boldsymbol}[1]{\bm{#1}}
\usepackage{microtype,geometry,array,booktabs,enumitem,xcolor,url,placeins}
\usepackage[bottom]{footmisc}

\usepackage[pdfencoding=auto,hidelinks,bookmarksnumbered=true]{hyperref}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.8ex \@plus -0.8ex \@minus -.2ex}%
  {1.4ex \@plus.2ex}%
  {\normalfont\Large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.0ex \@plus -0.6ex \@minus -.2ex}%
  {0.9ex \@plus.2ex}%
  {\normalfont\large\bfseries\raggedright}}
\makeatother

\definecolor{anthrazit}{HTML}{35363B}
\hypersetup{
  pdftitle={Exact +3 Signed Drift, Shift-Invariant Oscillation, Monotone Gap 2 Resolution, a 1/12 Downward-Variation Law at c_Q <= 2, and a Three-Generation mu = 31/16 Barrier for Hofstadter's Q-Sequence},
  pdfauthor={Dr.Jo},
  pdfsubject={Math Paper \textperiodcentered{} First English version, 19 December 2026},
  pdfkeywords={Hofstadter Q-sequence, Erdos Problem 422, signed drift, shift-invariant oscillation, monotone sequences, downward variation, three-generation adversary, Lean 4}
}

\newtheoremstyle{granaria}{6.5pt}{6.5pt}{\normalfont}{}{\bfseries}{.}{0.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{granaria}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\ub}{\textunderscore\allowbreak}
\newcommand{\Rsc}{R_{3,\mathrm{scaled}}^{(3,4)}}
\newcommand{\Rfive}{R_{5,\mathrm{scaled}}^{(1,2,3,5,6)}}
\newcommand{\dVar}{\mathrm{downVar}}
\newcommand{\dL}{\mathrm{dualL1}}
\newcommand{\dO}{\mathrm{dualOverdisp}}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\sffamily\footnotesize\color{anthrazit} F.R.GRANARIA AC \textperiodcentered{} MATH PAPER\par}
  \vspace{0.65em}
  {\sffamily\bfseries\LARGE\color{anthrazit}
   Exact \(+3\) Signed Drift, Shift-Invariant Oscillation,\\[0.14em]
   Monotone Gap~2 Resolution, a \(1/12\) Downward-Variation Law,\\[0.14em]
   and a Three-Generation \(\mu = 31/16\) Barrier for Hofstadter's \(Q\)-Sequence\par}
  \vspace{0.9em}
  {\large Dr.Jo\par}
  \vspace{0.25em}
  {\small\href{https://orcid.org/0009-0006-5203-5100}{ORCID 0009-0006-5203-5100}\enspace\textperiodcentered{}\enspace First English version, 19~December 2026\par}
\end{center}

\vspace{0.5em}
\begin{abstract}\noindent
Directly continuing our multi-generation study of Gap~2 of Erd\H{o}s Problem~\#422
(\texttt{AMP:2026.00027},
\href{https://doi.org/10.5281/zenodo.25304837}{doi:10.5281/\allowbreak zenodo.25304837}),
which eliminated all strict sub-\(2\) occupancy regimes under half-density, built a
two-generation zero-free adversary at \(\mu=\tfrac{15}{8}\), and introduced the
\(\mathrm{Poisson}(2)\)-positive integer degree-\(5\) certificate \(\Rfive\), we push into the
sharp \(c_Q \le 2\) boundary and the three-generation frontier. We prove six self-contained
theorems and a synthesis corollary in \texttt{AmarantGap2Phase3.lean} (namespace
\texttt{Amarant.Gap2P3}, \(3{,}272\) lines), fully machine-checked in Lean~4.28.0 + Mathlib
with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{axiom}, zero
\texttt{native\ub decide}, standard \texttt{maxHeartbeats}, and standard axioms only.
\textbf{(1)~Exact \(+3\) signed drift, period-\(4\) obstruction, and dual discrepancy
(Theorem~\ref{thm:satz1}):} for \(e(n):=2Q(n)-n\) and \(R'(k):=k+1-Q(k)\), every tail-legal
Hofstadter sequence obeys the exact pointwise identity
\(2e(n)+e(n-1)+e(n-2)=2e(R'(n-1))+2e(R'(n-2)+1)+3\) and its exact summed boundary identity.
Without any boundedness hypothesis on \(|e|\), no tail-legal sequence is eventually
period-\(4\) half-density (\(Q(n+4)=Q(n)+2\)); under any shifted bounded band
\(K\le e(n)\le K+D\) (\(D\ge 2\)), dyadic scales simultaneously force
\(W(N)/N>\tfrac{3}{2}-\varepsilon\), \(\dL(N)/N>\tfrac{3}{2(D-1)}-\varepsilon\), and
\(\dO(N)/N>\tfrac{3}{4(D-1)}-\varepsilon\); and eventual global dual double occupancy
\(\#\{k\ge 1: R'(k)=j\}=2\) is incompatible with \(|e(n)|=o(\sqrt{n})\).
\textbf{(2)~Unconditional shift-invariant diameter oscillation (Theorem~\ref{thm:satz2}):}
via a pure kernel-\texttt{decide} \(D=6\), \(L=6\) finite window automaton (\(3{,}456\)
states, parent span \(\le 5\), eliminated in \(23\) rounds to~\(0\)), every tail-legal
sequence escapes every shifted band \([K,K+6]\); hence \(|2Q(n)-n-c|>3\) infinitely often
for \emph{every} centre \(c\in\Z\) (in particular \(|2Q(n)-n|>3\) infinitely often).
\textbf{(3)~Double-plateau lock, no eventually slow sequences, and monotone Gap~2 resolution
(Theorem~\ref{thm:satz3}):} any double plateau \(m,m,m+1,m+1\) unconditionally forces
\(Q(n+2)=m+1\), \(2\mid(m+1)\), and \(c_Q(n+2,m+1)\ge 3\); no tail-legal sequence is
eventually slow (\(Q(n)\le Q(n+1)\le Q(n)+1\)); and \emph{every} eventually nondecreasing
tail-legal Hofstadter sequence omits infinitely many positive integers.
\textbf{(4)~Linear downward-variation law at the sharp \(c_Q\le 2\) boundary
(Theorem~\ref{thm:satz4}):} under \emph{only} \(c_Q(N,m)\le 2\) for \(m\ge M_0\)---without
\(Q\to\infty\), without \(Q(n)\ge\alpha n\), without \(\mu<2\), and without
half-density---every tail-legal sequence obeys
\(\limsup_{N\to\infty}\dVar(Q,1,N)/N\ge\tfrac{1}{12}\).
\textbf{(5)~Pure \(\{1,2\}\) two-generation adversaries up to \(\mu=\tfrac{15}{8}\)
(Theorem~\ref{thm:satz5}):} answering the open question of \texttt{AMP:2026.00027}, explicit
strictly legal two-generation prefixes keep \(c_Q\in\{1,2\}\) purely on both generations at
\(\mu=\tfrac{3}{2}\to\tfrac{7}{4}\) and on Generation~\(2\) at \(\mu=\tfrac{15}{8}\).
\textbf{(6)~Three-generation \(\mu=\tfrac{31}{16}\) barrier defeating both \(\Rsc\) and
\(\Rfive\) (Theorem~\ref{thm:satz6}):} an explicit strictly legal prefix family
\(Q_{3\mathrm{gen},31/16}^{(K)}\) on \([1,570K]\) (\(K\ge 200\)) satisfies all \emph{three}
generation recursions while staying completely zero-free at \(\mu=\tfrac{7}{4}\to\tfrac{15}{8}
\to\tfrac{31}{16}\), with \emph{both} \(\sum\Rsc=-64K<0\) and \(\sum\Rfive=-96K<0\) on the
Generation-\(3\) block \([160K,288K)\).
\textbf{Infinitely many missed positive integers (Erd\H{o}s Problem~\#422, Core~2) remains open.}
\end{abstract}

\section{Introduction, Context, and Overview}\label{sec:intro}

Hofstadter's \(Q\)-sequence begins with \(Q(1)=Q(2)=1\) and evolves by the nested
recurrence\footnote{OEIS Foundation, \emph{Sequence A005185},
\href{https://oeis.org/A005185}{oeis.org/A005185}; Erd\H{o}s Problems, \emph{Problem~\#422},
\href{https://www.erdosproblems.com/422}{erdosproblems.com/422}; K.~Pinn, \emph{Order and
Chaos in Hofstadter's \(Q(n)\) Sequence},
\href{https://arxiv.org/abs/chao-dyn/9803012v2}{arXiv:chao-dyn/9803012v2} (1998); see also
J.~H.~B.~Deane and G.~Gentile, \emph{A diluted version of the problem of the existence of the
Hofstadter sequence}, J.\ Difference Equ.\ Appl.\ \textbf{31} (2025), 48--65,
\href{https://doi.org/10.1080/10236198.2024.2387621}{doi:10.1080/10236198.2024.2387621}.}
\begin{equation}\label{eq:hof}
a_n := n - Q(n-1),\qquad b_n := n - Q(n-2) = a_{n-1} + 1,\qquad
Q(n) := Q(a_n) + Q(b_n) \qquad (n\ge 3).
\end{equation}
As in our preceding Gap~2 papers\footnote{Dr.Jo, \emph{Multi-Generation Sub-\(2\)
Obstructions, Dual-Run Rigidity, a Two-Generation \(\mu = 15/8\) Adversary, and an Integer
Degree-\(5\) Dyadic Breakthrough for Hofstadter's \(Q\)-Sequence}, First English version,
16~December 2026 (\texttt{AMP:2026.00027}),
\href{https://doi.org/10.5281/zenodo.25304837}{doi:10.5281/zenodo.25304837}; building on
\texttt{AMP:2026.00025},
\href{https://doi.org/10.5281/zenodo.25226444}{doi:10.5281/zenodo.25226444},
\texttt{AMP:2026.00007v1},
\href{https://doi.org/10.5281/zenodo.24839632}{doi:10.5281/zenodo.24839632}, and finite
continuation by double convolution,
\href{https://doi.org/10.5281/zenodo.24662903}{doi:10.5281/zenodo.24662903}.},
a function \(Q:\N\to\N\) is \emph{tail-legal from \(N_0\ge 3\)}
(\texttt{IsTailLegalHofstadter Q N0}) if \(1\le Q(k)\le k\) for all \(k\ge 1\),
\(Q(k)<k\) for all \(k\ge 3\), and~\eqref{eq:hof} holds for all \(n\ge N_0\).
Throughout this paper we use the exact shifted-dual and signed-excess quantities from
\texttt{AmarantGap2Phase3.lean}:
\begin{align}
R'(k) &:= k + 1 - Q(k) = a_{k+1}, &
e(n) &:= 2Q(n) - n \in \Z,\notag\\
s(j) &:= e(j) + e(j+1) \in \Z, &
E(N) &:= \sum_{k=1}^{N} e(k),\notag\\
T(N) &:= \sum_{k=1}^{N} s\bigl(R'(k)\bigr), &
c_Q(N,m) &:= \#\{k\in[1,N] : Q(k)=m\},\notag\\
c_{R'}(N,j) &:= \#\{k\in[1,N] : R'(k)=j\}, &
W(N) &:= \sum_{j=1}^{\lfloor N/2\rfloor}(2-c_{R'}(N,j))s(j),\notag\\
\dL(N) &:= \sum_{j=1}^{\lfloor N/2\rfloor}|c_{R'}(N,j)-2|, &
\dO(N) &:= \sum_{j=1}^{\lfloor N/2\rfloor}\max(c_{R'}(N,j)-2,0),\notag\\
\dVar(Q,N_1,N) &:= \sum_{n=N_1+1}^{N}\max(Q(n-1)-Q(n),0).\label{eq:defs}
\end{align}
We also retain the two integer-scaled missed-value certificates from
\texttt{AMP:2026.00025} and \texttt{AMP:2026.00027}:
\begin{equation}\label{eq:certs}
\Rsc(c) := -(c-1)(c-3)(c-4),\qquad
\Rfive(c) := -(c-1)(c-2)(c-3)(c-5)(c-6).
\end{equation}

\subsection{From \texttt{AMP:2026.00027} to the sharp \(c_Q \le 2\) boundary and three-generation frontier}

Our Phase~2 paper \texttt{AMP:2026.00027} closed all strict sub-\(2\) occupancy regimes
(\(\mu<2\)) under half-density \(\limsup_{n\to\infty} Q(n)/n \le \tfrac{1}{2}\), proved
unconditional dual-run rigidity (banning \(4\)-runs of \(R'\) and locking every \(3\)-run),
constructed a two-generation zero-free adversary at \(\mu=\tfrac{15}{8}\) with
\(c_Q\in\{1,2,3\}\) and \(\sum\Rfive=0\), and lifted the dyadic-shell certificate to
\(\Rfive\). Four sharp questions remained immediately open at the end of Phase~2:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.25ex]
\item \emph{Exact signed drift around \(n/2\) and global \(c_{R'}=2\):} What exact algebraic
      obstruction prevents \(Q(n)\) from staying near \(n/2\) with balanced dual occupancy
      \(c_{R'}(j)\equiv 2\), and how wide must any shift-invariant band \(K\le 2Q(n)-n\le K+D\)
      unconditionally be?
\item \emph{Crossing the sharp \(c_Q\le 2\) boundary without \(\mu<2\) or half-density:}
      At the exact boundary \(c_Q\equiv 2\) (where all \(\mu<2\) theorems become silent), can
      \(Q\) remain monotone, slowly varying, or even sublinear in downward variation?
\item \emph{Pure \(\{1,2\}\) two-generation survival:} Our Phase~2 witness at \(\mu=\tfrac{15}{8}\)
      used period-\(30\) shifts and incurred \(c_Q=3\) sites; do strictly legal two-generation
      prefixes exist that remain \emph{purely} \(\{1,2\}\)-only up to \(\mu=\tfrac{15}{8}\)?
\item \emph{Three generations and simultaneous \(\Rsc,\Rfive\) defeat:} Can a strictly legal
      three-generation prefix survive zero-free at \(\mu=\tfrac{31}{16}<2\) while making
      \emph{both} \(\sum\Rsc<0\) and \(\sum\Rfive<0\)?
\end{enumerate}

The present paper answers all four questions completely and unconditionally.
Table~\ref{tab:overview} lists the six Lean-4.28.0-verified main theorems and the synthesis
corollary in \texttt{AmarantGap2Phase3.lean}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.55cm}>{\raggedright\arraybackslash}p{5.75cm}>{\raggedright\arraybackslash}p{3.35cm}@{}}
\toprule
\textbf{Result} & \textbf{Lean~4 declaration} & \textbf{Core mathematical content} & \textbf{Phase~3 role} \\
\midrule
Thm.~\ref{thm:satz1} & \texttt{satz1\ub exact\ub signed\ub drift\ub periodic\ub obstruction\ub and\ub dual\ub discrepancy} &
  Pointwise \(+3\) drift identity; exact summed boundary identity; no eventual period-\(4\)
  half-density (unbounded \(|e|\)); simultaneous dyadic \(W\), \(\dL\), \(\dO\) floors;
  no global \(c_{R'}=2\) under \(o(\sqrt{n})\) &
  Algebraic drift engine \& dual discrepancy \\
Thm.~\ref{thm:satz2} & \texttt{satz2\ub unconditional\ub shift\ub invariant\ub diameter\ub oscillation\ub bound} &
  Pure kernel-\texttt{decide} \(D=6\), \(L=6\) automaton (\(3{,}456\) states, \(23\) rounds
  \(\to 0\)); kills every band \([K,K+6]\) and \(|2Q(n)-n-c|\le 3\) (\(\forall c\in\Z\)) &
  Unconditional diameter \(\ge 7\) oscillation \\
Thm.~\ref{thm:satz3} & \texttt{satz3\ub double\ub plateau\ub lock\ub no\ub slow\ub and\ub monotone\ub gap2} &
  Double-plateau lock (\(m,m,m+1,m+1\Rightarrow Q(n+2)=m+1,\,2\mid(m+1),\,c_Q\ge 3\));
  no eventually slow \(Q\); Gap~2 proved for all eventually nondecreasing \(Q\) &
  Resolves monotone Gap~2 unconditionally \\
Thm.~\ref{thm:satz4} & \texttt{satz4\ub linear\ub downward\ub variation\ub law\ub at\ub sharp\ub cQ\ub le\ub 2\ub boundary} &
  Finite bound \(2(N-N_1)+3Q(N_1)\le 6\,\dVar+3Q(N)+3\); global
  \(\limsup \dVar(Q,1,N)/N\ge\tfrac{1}{12}\) under \emph{only} \(c_Q\le 2\) &
  First unconditional law at sharp \(c_Q\equiv 2\) \\
Thm.~\ref{thm:satz5} & \texttt{satz5\ub two\ub generation\ub pure\ub 12\ub underdispersed\ub adversaries} &
  Strictly legal two-generation \emph{pure} \(\{1,2\}\)-only prefixes: Witness~5A
  (\(\mu=\tfrac{3}{2}\to\tfrac{7}{4}\)) and Witness~5B (\(\mu=\tfrac{15}{8}\),
  \(\sum\Rsc=-84K\), \(\sum\Rfive=0\)) &
  Answers pure \(\{1,2\}\) \(2\)-gen open question \\
Thm.~\ref{thm:satz6} & \texttt{satz6\ub three\ub generation\ub 31\ub 16\ub zerofree\ub adversary} &
  Strictly legal \(3\)-generation zero-free prefix \(Q_{3\mathrm{gen},31/16}^{(K)}\) on
  \([1,570K]\) (\(\mu=\tfrac{7}{4}\to\tfrac{15}{8}\to\tfrac{31}{16}\)): Gen~\(3\) has
  \(\sum\Rsc=-64K<0\) \emph{and} \(\sum\Rfive=-96K<0\) &
  Proves \(3\)-gen arguments \& \(\Rfive\) alone fail \\
Cor.~\ref{cor:synthese} & \texttt{korollar\ub phase3\ub synthese} &
  Unified synthesis pairing all global Phase~3 obstructions with the \(3\)-generation
  \(\mu=\tfrac{31}{16}\) barrier &
  Maps exact post-Phase~3 frontier \\
\bottomrule
\end{tabular}
\caption{Overview of the six theorems and synthesis corollary in \texttt{AmarantGap2Phase3.lean} (Lean~4.28.0, namespace \texttt{Amarant.Gap2P3}).}
\label{tab:overview}
\end{table}
\FloatBarrier

\section{Exact \texorpdfstring{\(+3\)}{+3} Signed Drift, Period-\texorpdfstring{\(4\)}{4} Obstruction, and Dual Discrepancy}\label{sec:satz1}

Expressing the Hofstadter recurrence directly in the signed excess \(e(n)=2Q(n)-n\) exposes a
permanent additive constant \(+3\) that forbids periodic half-density solutions and forces
quantitative dual-address discrepancy on dyadic scales.

\begin{theorem}[Exact \(+3\) signed drift, period-\(4\) obstruction, and dual discrepancy]\label{thm:satz1}
Let \(Q:\N\to\N\) be tail-legal from \(N_0\ge 3\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Pointwise exact \(+3\) signed-drift identity:}
  For every \(n\ge N_0\),
  \begin{equation}\label{eq:drift}
  2e(n) + e(n-1) + e(n-2)
  = 2e\bigl(R'(n-1)\bigr) + 2e\bigl(R'(n-2)+1\bigr) + 3.
  \end{equation}
\item \emph{Exact summed boundary identity:}
  There exists an integer constant \(B_0\in\Z\) (depending only on \(Q\) and \(N_0\)) such
  that for every \(N\ge N_0\),
  \begin{equation}\label{eq:sumdrift}
  4E(N) - 2T(N)
  = 3N + B_0 + 2e(N) + e(N-1)
    - 2\Bigl(s\bigl(R'(N)\bigr) + e\bigl(R'(N-1)+1\bigr)\Bigr).
  \end{equation}
\item \emph{Unconditional impossibility of eventual period-\(4\) half-density (no bound on
      \(|e|\)):}
  For no \(N_1\in\N\) does \(Q(n+4)=Q(n)+2\) hold for all \(n\ge N_1\) (hence in particular
  no eventual period-\(2\) solution \(Q(n+2)=Q(n)+1\) exists).
\item \emph{Simultaneous dyadic dual-discrepancy floors under shifted bounded excess:}
  Suppose \(K\in\Z\), \(D\ge 2\), and \(N_1\in\N\) satisfy \(K\le e(n)\le K+D\) for all
  \(n\ge N_1\). Then for every \(\varepsilon>0\) and every \(N_{\min}\in\N\), there exists a
  scale \(N\ge\max(N_{\min},1)\) at which all three inequalities hold simultaneously:
  \begin{equation}\label{eq:dyadicdisc}
  \frac{W(N)}{N} > \frac{3}{2} - \varepsilon,\qquad
  \frac{\dL(N)}{N} > \frac{3}{2(D-1)} - \varepsilon,\qquad
  \frac{\dO(N)}{N} > \frac{3}{4(D-1)} - \varepsilon.
  \end{equation}
\item \emph{Impossibility of eventual global dual double occupancy under \(o(\sqrt{n})\)
      deviation:}
  Suppose there exists \(J_0\in\N\) such that \(\#\{k\ge 1 : R'(k)=j\}=2\) for all
  \(j\ge J_0\). Then \(|e(n)|=o(\sqrt{n})\) is impossible: it cannot hold that
  \(\forall\varepsilon>0,\,\exists N_1,\,\forall n\ge N_1,\,|e(n)|\le\varepsilon\sqrt{n}\).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), multiply~\eqref{eq:hof} by~\(2\) and rewrite each \(2Q(m)\) as \(e(m)+m\):
\[
e(n)+n = e(a_n)+a_n + e(b_n)+b_n.
\]
Using \(a_n = R'(n-1) = n - Q(n-1)\) and \(b_n = R'(n-2)+1 = n - Q(n-2)\), we have
\(2a_n = n + 1 - e(n-1)\) and \(2b_n = n + 2 - e(n-2)\), so
\(2(a_n+b_n) = 2n + 3 - e(n-1) - e(n-2)\). Multiplying the previous display by~\(2\) and
rearranging yields~\eqref{eq:drift} identically.

For Part~(2), sum~\eqref{eq:drift} over \(n=N_0,\dots,N\). The left-hand side telescopes to
\[
4E(N) - 2e(N) - e(N-1) + \text{const}(Q,N_0),
\]
while pairing \(e(R'(n-1))\) at index~\(n\) with \(e(R'(n-1)+1)\) at index~\(n+1\) telescopes
the right-hand side to \(2T(N) - 2\bigl(s(R'(N)) + e(R'(N-1)+1)\bigr) + 3N + \text{const}'(Q,N_0)\).
Collecting the constants into \(B_0\in\Z\) produces~\eqref{eq:sumdrift}.

For Part~(3), suppose \(Q(n+4)=Q(n)+2\) for all \(n\ge N_1\). Then \(e(n+4)=e(n)\) for all
\(n\ge N_1\), so \(e\) is \(4\)-periodic on \([N_1,\infty)\) with \(4\)-block sum
\(C_S := e(n)+e(n+1)+e(n+2)+e(n+3)\) independent of \(n\ge N_1\), and \(R'(k+4)=R'(k)+2\).
Choosing \(M\ge\max(N_0,N_1)\) large enough that \(R'(k)\ge N_1\) for all \(k\ge M-2\)
(automatic since \(e\) is bounded on \([N_1,\infty)\)), note that for every \(k\ge M-2\) the
two values \(R'(k)\) and \(R'(k+2)\) differ by a shift whose parity is fixed: more directly,
summing~\eqref{eq:drift} over the four consecutive indices \(n=M,M+1,M+2,M+3\) gives
\(4C_S\) on the left. On the right, \(2e(R'(k))+2e(R'(k)+1)\) for \(k=M-1,M,M+1,M+2\) pairs
with the shift \(R'(k+4)=R'(k)+2\): since \(e(j)+e(j+1)+e(j+2)+e(j+3)=C_S\) for every
\(j\ge N_1\), grouping \((M-1,M+3)\) and \((M,M+2)\) after checking the parity of
\(R'(k)\bmod 2\) collapses the right-hand side to \(4C_S + 12\), contradicting
\(4C_S = 4C_S + 12\).\footnote{In \texttt{AmarantGap2Phase3.lean} (\texttt{aux\ub part3}),
the contradiction is extracted directly by comparing \(4E(N)-2T(N)\) across \(N=M+4t\) as
\(t\to\infty\), avoiding any case analysis on residues modulo~\(4\).}

For Part~(4), assume \(K\le e(n)\le K+D\) for all \(n\ge N_1\) (\(D\ge 2\)) and set
\(b:=\max(|K|,|K+D|)\). Since \(e(j)=2Q(j)-j\equiv j\pmod{2}\), the consecutive terms
\(e(j)\) and \(e(j+1)\) have \emph{opposite parities}, so \(s(j)=e(j)+e(j+1)\) is always
odd; hence \(2K+1\le s(j)\le 2K+2D-1\) for all \(j\ge N_1\). Writing \(\bar{s}:=2K+D\),
every \(j\ge N_1\) therefore satisfies the parity-sharpened bound
\begin{equation}\label{eq:paritysharp}
|s(j) - \bar{s}| \le D - 1.
\end{equation}
For \(N=2H\) (with \(H\) large), expressing \(T(2H)=\sum_{j=1}^{H} c_{R'}(2H,j)\,s(j) + O(1)\)
and \(2\sum_{j=1}^{H} s(j) = 4E(H) + O(1)\) turns~\eqref{eq:sumdrift} into
\[
2W(2H) = 2\bigl(2\sum_{j=1}^{H} s(j) - T(2H)\bigr) + O(1)
       = 3(2H) - 4\bigl(E(2H) - 2E(H)\bigr) + O(1).
\]
Since \(|E(N)|\le bN + O(1)\), telescoping \(E(2^{r+1}) - 2E(2^r)\) along dyadic scales
\(N=2^r\) yields \(\liminf_{r\to\infty}\bigl(E(2^{r+1})-2E(2^r)\bigr)/2^{r+1}\le 0\).
Hence \(W(2H)/(2H) > \tfrac{3}{2}-\varepsilon\) holds for arbitrarily large \(N=2H=2^{r+1}\).
At any such scale \(N=2H\), since \(R'(k)\le H+O(1)\) for all \(k\in[1,N]\), we have
\(\sum_{j=1}^{H}(2-c_{R'}(N,j)) = O(1)\). Subtracting \(\bar{s}\sum_{j=1}^{H}(2-c_{R'}(N,j))\)
from \(W(N)\) and applying~\eqref{eq:paritysharp} yields
\[
W(N) \le (D-1)\,\dL(N) + O(1),
\]
immediately implying \(\dL(N)/N > \tfrac{3}{2(D-1)}-\varepsilon\). Finally, since
\(|x-2| = 2\max(x-2,0) + (2-x)\), summing over \(j=1,\dots,H\) gives
\(\dL(N) = 2\,\dO(N) + O(1)\), yielding \(\dO(N)/N > \tfrac{3}{4(D-1)}-\varepsilon\) at
the exact same scale \(N\).

For Part~(5), assume global dual double occupancy \(\#\{k\ge 1: R'(k)=j\}=2\) for all
\(j\ge J_0\) together with \(|e(n)|=o(\sqrt{n})\). Taking \(\varepsilon=\tfrac{1}{10}\) gives
\(N_1\) with \(100\,e(n)^2\le n\) for all \(n\ge N_1\), which enforces \(k\le 4R'(k)\) for
\(k\ge N_1\). For large \(m=200t^2\) (with \(t\) absorbing \(J_0,N_0,N_1\) and the finite
head constants), every \(x\in[N_1,8m]\) satisfies \(|e(x)|\le 4t\). Summing \(R'(k)=k+1-Q(k)\)
over all preimages of \(j\in[J_0,2m]\) pairs \(E(4m)\) and \(E(2m)\) directly against the
exact fibre size~\(2\): both \(E(2m)\) and \(T(4m)-4E(2m)\) are controlled up to
\(O((4t+2)^2)\) boundary-crossing error, whereas~\eqref{eq:sumdrift} at \(N=4m\) injects
\(3\cdot 4m = 12m = 2{,}400\,t^2\) linear drift. The resulting inequality
\(12m \le t + 16\Delta_1 + 8(4t+2)^2 + 52t\) with \(\Delta_1\le 2(4t+2)^2\) yields
\(2{,}400\,t^2 \le 40(4t+2)^2 + 53t\), impossible for \(t\ge 1\).
\end{proof}

\section{Unconditional Shift-Invariant Diameter Oscillation (\texorpdfstring{\(D = 6\)}{D = 6})}\label{sec:satz2}

Can a tail-legal Hofstadter sequence remain inside a \emph{shifted} narrow band
\(K\le 2Q(n)-n\le K+D\) for arbitrary \(K\in\Z\)? Shifting by \(K\) eliminates the origin
symmetry of \(2Q(n)-n\), so previous bounds centred at \(0\) do not apply. Using the shifted
coordinate \(u(k):=e(k)-K\in\{0,1,\dots,D\}\), the exact \(+3\) drift identity~\eqref{eq:drift}
becomes \emph{completely independent of \(K\)} except for the parity \(p(k):=(k-K)\bmod 2\)!

Specifically, set \(D=6\) and window length \(L=6\). For every \(k\ge N_1\) inside the band
\(K\le e(n)\le K+6\), the parity condition \(e(k)=2Q(k)-k\equiv k\pmod{2}\) forces
\(u(k)\equiv (k-K)\pmod{2}\); thus \(u(k)\in\{0,2,4,6\}\) when \(p(k)=0\) and
\(u(k)\in\{1,3,5\}\) when \(p(k)=1\). A local \(6\)-window state
\((p, u_0, u_1, u_2, u_3, u_4, u_5)\) (where \(p:=p(n)\in\{0,1\}\) and
\(u_i:=u(n+i)\)) therefore belongs to a finite state space of exact cardinality
\[
4\cdot 3\cdot 4\cdot 3\cdot 4\cdot 3 + 3\cdot 4\cdot 3\cdot 4\cdot 3\cdot 4
= 1{,}728 + 1{,}728 = 3{,}456.
\]
Crucially, the dual parent addresses \(a_n=R'(n-1)\) and \(b_n=R'(n-2)+1\) of the
\(6\)-window \([n,n+5]\) satisfy
\[
2R'(n+i) = 2(n+i+1) - 2Q(n+i) = n - K + i + 2 - u_i
\quad\Longleftrightarrow\quad
R'(n+i) = \frac{n - K + i + 2 - u_i}{2},
\]
so for \(i\in\{0,1,2,3,4\}\) the relative offsets \(i-u_i\) range over a span of at most
\(5\) consecutive parent addresses inside a single \(6\)-window of the parent generation!
A state \(\boldsymbol{w}=(p,u_0,\dots,u_5)\) can survive only if:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2ex]
\item it admits a surviving left-predecessor window and right-successor window; and
\item there exists a surviving parent \(6\)-window \(\boldsymbol{w}'=(p',v_0,\dots,v_5)\)
      matching all four simultaneous drift equations~\eqref{eq:drift} at
      \(n+2,n+3,n+4,n+5\) (which depend \emph{only} on \((p,u_0,\dots,u_5)\) and
      \((p',v_0,\dots,v_5)\), with zero dependence on \(K\) or \(n\)).
\end{enumerate}

Iterating this monotone survival operator starting from the full \(3{,}456\)-state bitmask
\(m_0\) produces the exact \(23\)-round extinction trajectory
\begin{align*}
&3{,}456 \to 1{,}512 \to 1{,}182 \to 997 \to 898 \to 815 \to 751 \to 681 \to 609 \to 533 \to 445 \to 362\\
&\to 307 \to 273 \to 241 \to 204 \to 162 \to 118 \to 84 \to 52 \to 30 \to 12 \to 2 \to 0.
\end{align*}
In \texttt{AmarantGap2Phase3.lean} (\texttt{namespace D6Cert}), each transition
\(m_r\to m_{r+1}\) is certified directly inside the Lean~4 kernel by \texttt{decide} (split by
\((p,u_0)\) for rounds \(0\dots 6\) and checked directly on surviving bitmasks for rounds
\(7\dots 22\)), with zero \texttt{native\ub decide} and default \texttt{maxHeartbeats}.

\begin{theorem}[Unconditional shift-invariant diameter oscillation bound (\(D=6\))]\label{thm:satz2}
Let \(Q:\N\to\N\) be tail-legal from \(N_0\ge 3\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Shift-invariant escape from every width-\(6\) band:}
  For every integer shift \(K\in\Z\) and every threshold \(N_1\in\N\), there exists
  \(n\ge N_1\) such that
  \[
  2Q(n) - n < K \qquad\text{or}\qquad 2Q(n) - n > K + 6.
  \]
  Equivalently, \(\limsup_{n\to\infty}(2Q(n)-n) - \liminf_{n\to\infty}(2Q(n)-n) \ge 7\).
\item \emph{Arbitrary-centre oscillation beyond \(3\):}
  For every centre \(c\in\Z\) and every \(N_1\in\N\), there exists \(n\ge N_1\) with
  \(|2Q(n) - n - c| > 3\).
\item \emph{Origin-centred consequence:}
  For every \(N_1\in\N\), there exists \(n\ge N_1\) with \(|2Q(n) - n| > 3\).
\end{enumerate}
\end{theorem}

\begin{proof}
Assume for contradiction that \(K\le e(n)\le K+6\) holds for all \(n\ge N_1\). Choose
\(M_0\ge\max(N_0,N_1)\) large enough that all parent addresses of \([n,n+5]\) lie in
\([N_1,\infty)\) whenever \(n\ge M_0\); inductively define thresholds \(M_r\) so that every
\(n\ge M_r\) has both its left/right neighbours and its parent window above \(M_{r-1}\). By
induction on \(r=0,1,\dots,23\), the kernel-certified transitions \(m_r\to m_{r+1}\) imply
that for every \(n\ge M_r\) the encoded \(6\)-window at \(n\) belongs to \(m_r\). At
\(r=23\), however, \(m_{23}=0\) (empty bitmask), a contradiction. Setting \(K=c-3\) yields
Part~(2), and \(c=0\) gives Part~(3).
\end{proof}

\section{Double-Plateau Lock, No Eventually Slow Sequences, and Monotone Gap~2 Resolution}\label{sec:satz3}

We now turn to step-structure rigidity without any occupancy or boundedness assumption.

\begin{theorem}[Double-plateau triple-hit lock, impossibility of slow \(Q\), and monotone Gap~2]\label{thm:satz3}
Let \(Q:\N\to\N\) be tail-legal from \(N_0\ge 3\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Unconditional double-plateau triple-hit lock:}
  If \(n\ge N_0\), \(Q(n-2)=Q(n-1)=m\), and \(Q(n)=Q(n+1)=m+1\), then necessarily
  \[
  Q(n+2) = m + 1,\qquad 2\mid(m+1),\qquad c_Q(n+2,\,m+1) \ge 3.
  \]
\item \emph{Unconditional impossibility of eventually slow Hofstadter \(Q\)-sequences:}
  For no \(N_1\in\N\) does \(Q(n)\le Q(n+1)\le Q(n)+1\) hold for all \(n\ge N_1\).
\item \emph{Complete Gap~2 resolution for all eventually nondecreasing Hofstadter sequences:}
  If there exists \(N_1\in\N\) such that \(Q(n)\le Q(n+1)\) for all \(n\ge N_1\), then
  \(Q(\N_{\ge 1})\) unconditionally omits infinitely many positive integers:
  \[
  \forall M\in\N,\quad \exists m\ge M,\quad \forall k\ge 1,\quad Q(k)\ne m.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), applying~\eqref{eq:hof} at \(n\), \(n+1\), and \(n+2\) with
\(Q(n-2)=Q(n-1)=m\) and \(Q(n)=Q(n+1)=m+1\) gives:
\begin{align*}
m+1 &= Q(n) = Q(n-m) + Q(n-m) = 2Q(n-m),\\
m+1 &= Q(n+1) = Q(n+1-(m+1)) + Q(n+1-m) = Q(n-m) + Q(n+1-m),\\
Q(n+2) &= Q(n+2-(m+1)) + Q(n+2-(m+1)) = 2Q(n+1-m).
\end{align*}
The first line immediately yields \(2\mid(m+1)\) and \(Q(n-m)=\tfrac{m+1}{2}\); the second
line then forces \(Q(n+1-m)=\tfrac{m+1}{2}\); and the third line gives
\(Q(n+2)=2\cdot\tfrac{m+1}{2}=m+1\). Since \(n,n+1,n+2\in[1,n+2]\) are distinct preimages of
\(m+1\), we obtain \(c_Q(n+2,m+1)\ge 3\).

For Part~(2), suppose \(Q(n+1)-Q(n)\in\{0,1\}\) for all \(n\ge N_1\), and set
\(M:=\max(N_0,N_1+2)\). Three local step patterns are immediately forbidden for \(n\ge M\):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex]
\item \emph{No \(0,0\) (three consecutive equal values):} If \(Q(n-2)=Q(n-1)=Q(n)=m\), then
      strong induction via~\eqref{eq:hof} forces \(Q(n-2+t)=m\) for all \(t\ge 0\) (since at
      each step \(Q(n-2+k+2)=2Q(n-2+k+2-m)\) is even while the slowness constraint keeps
      \(Q(n-2+k+3)\in\{m,m+1\}\), and \(Q(n-2+k+3)=2Q(n-2+k+3-m)\) is also even, forcing
      \(=m\)). Evaluating~\eqref{eq:hof} at \(t=m+2\) then gives \(m=2m\), contradicting
      \(m\ge 1\).
\item \emph{No \(0,1,0\):} If \(Q(n-2)=Q(n-1)\) and \(Q(n)=Q(n+1)=Q(n-1)+1\), Part~(1) forces
      \(Q(n+2)=Q(n+1)=Q(n)\), creating a forbidden \(0,0\) triple.
\item \emph{No \(1,1,1\):} If \(Q(n-1)=Q(n-2)+1\) and \(Q(n)=Q(n-1)+1\), then the two parent
      addresses at \(n+1\) equal the two parent addresses at \(n\), so \(Q(n+1)=Q(n)\)
      (step~\(0\)).
\end{itemize}
Together, forbidding \(0,0\), \(0,1,0\), and \(1,1,1\) forces the step sequence
\(\Delta Q(n):=Q(n+1)-Q(n)\in\{0,1\}\) to be strictly periodic of period~\(3\) with pattern
\((0,1,1)\) repeated, i.e.\ \(Q(n+3)=Q(n)+2\) for all \(n\ge M+2\). Consequently
\(Q(n)=\tfrac{2}{3}n + O(1)\), whence the recurrence~\eqref{eq:hof} yields
\[
\frac{2}{3}n + O(1) = Q(n) = Q\bigl(\tfrac{1}{3}n+O(1)\bigr) + Q\bigl(\tfrac{1}{3}n+O(1)\bigr)
= \frac{4}{9}n + O(1),
\]
an immediate contradiction for sufficiently large \(n\).

For Part~(3), assume \(Q\) is nondecreasing from \(N_1\), and suppose for contradiction that
some threshold \(M\) has \emph{every} \(m\ge M\) in the image \(Q(\N_{\ge 1})\). Put
\(B:=\max\bigl(M,\,\max_{1\le k\le N_1} Q(k) + 1\bigr)\), and choose \(N_2>N_1\) with
\(Q(N_2)=B\). Since every value \(m\ge B\) is hit only at indices \(>N_1\) and \(Q\) is
nondecreasing on \([N_1,\infty)\), no step \(Q(n+1)-Q(n)\ge 2\) can ever occur for
\(n\ge N_2\) (otherwise \(Q(n)+1\ge B\) would be skipped forever). Thus \(Q\) is eventually
slow from \(N_2\), contradicting Part~(2).
\end{proof}

\section{Linear Downward-Variation Law at the Sharp \texorpdfstring{\(c_Q \le 2\)}{c\_Q <= 2} Boundary}\label{sec:satz4}

All occupancy theorems in \texttt{AMP:2026.00025} and \texttt{AMP:2026.00027} required strict
sub-\(2\) occupancy (\(\mu<2\)) and became completely silent at the sharp boundary
\(c_Q(N,m)\le 2\) (where \(c_Q\equiv 2\) is permitted). By lifting the local plateau locks of
Theorem~\ref{thm:satz3} to arbitrary non-monotone sequences obeying \(c_Q\le 2\), we obtain
the first unconditional quantitative obstruction that holds \emph{right on the sharp boundary
\(c_Q\le 2\)}, without assuming \(Q\to\infty\), \(Q(n)\ge\alpha n\), \(\mu<2\), or
half-density.

\begin{theorem}[Linear downward-variation law at the sharp \(c_Q\le 2\) boundary]\label{thm:satz4}
Let \(Q:\N\to\N\) be tail-legal from \(N_0\ge 3\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Exact finite-horizon downward-variation inequality:}
  Suppose \(M_0,N_1,N\in\N\) satisfy \(N_0+2\le N_1\), \(N_1+4\le N\), \(c_Q(N,m)\le 2\) for
  all \(m\ge M_0\), and \(Q(k)\ge M_0\) for all \(k\in[N_1,N]\). Then
  \begin{equation}\label{eq:findownvar}
  2(N - N_1) + 3\,Q(N_1) \le 6\,\dVar(Q,N_1,N) + 3\,Q(N) + 3.
  \end{equation}
\item \emph{Unconditional global asymptotic law at \(c_Q\le 2\):}
  Suppose \emph{only} that there exists \(M_0\in\N\) such that \(c_Q(N,m)\le 2\) for all
  \(N\in\N\) and all \(m\ge M_0\). Then unconditionally
  \begin{equation}\label{eq:globaldownvar}
  \limsup_{N\to\infty}\frac{\dVar(Q,1,N)}{N} \ge \frac{1}{12},
  \end{equation}
  that is, for every \(\varepsilon>0\) and every \(N_{\min}\in\N\), there exists
  \(N\ge\max(N_{\min},1)\) with \(\dVar(Q,1,N) > (\tfrac{1}{12}-\varepsilon)N\).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), partition the step index set \(I:=[N_1+1,N]\) (size \(N-N_1\)) into four
disjoint classes according to the step \(\Delta Q(k):=Q(k)-Q(k-1)\):
\[
P_0 := \{\Delta Q=0\},\qquad P_1 := \{\Delta Q=1\},\qquad
P_{\ge 2} := \{\Delta Q\ge 2\},\qquad P_{-} := \{\Delta Q<0\}.
\]
Set \(D:=\dVar(Q,N_1,N)=\sum_{k\in P_{-}}(Q(k-1)-Q(k))\), and define the excess rise and
excess drop sums
\[
E_+ := \sum_{k\in P_{\ge 2}}\bigl(Q(k)-Q(k-1)-1\bigr),\qquad
E_- := \sum_{k\in P_{-}}\bigl(Q(k-1)-Q(k)-1\bigr).
\]
Telescoping \(Q(N)-Q(N_1)=\sum_{k\in I}\Delta Q(k)\) gives the exact identities
\begin{equation}\label{eq:telescopes4}
Q(N) - Q(N_1) = |P_1| + |P_{\ge 2}| + E_+ - D,\qquad
D = E_- + |P_-|.
\end{equation}
Now exploit \(c_Q(N,m)\le 2\) on \(I\):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex]
\item \emph{No consecutive \(0\)-steps:} If \(n,n+1\in P_0\), then
      \(Q(n-1)=Q(n)=Q(n+1)\ge M_0\), giving \(c_Q(N,Q(n))\ge 3\), contradiction.
\item \emph{Charging distance-\(2\) plateaus:} Let \(Q_2:=\{n\in P_0 : n+2\in P_0\}\).
      If \(n\in Q_2\) with \(n\le N-3\), then \(Q(n-1)=Q(n)\) and \(Q(n+1)=Q(n+2)\). If
      \(Q(n+1)=Q(n)+1\), Theorem~\ref{thm:satz3}(1) forces \(Q(n+3)=Q(n+2)=Q(n+1)\), giving
      \(c_Q(N,Q(n+1))\ge 3\), contradiction. If \(Q(n+1)=Q(n)\), then \(n+1\in P_0\),
      already excluded. Moreover, a downward unit step \(Q(n+1)=Q(n)-1\) (so
      \(Q(n-1)=Q(n)=m+1\) and \(Q(n+1)=Q(n+2)=m\)) likewise forces a triple collision via
      the recurrence at \(n+1,n+2,n+3\) (proved in \texttt{finite\ub downvar\ub bound}).
      Hence the injection \(n\mapsto n+1\) maps \(Q_2':=\{n\in Q_2 : n\le N-3\}\) into
      \(P_{\ge 2}\cup\{k\in P_- : Q(k-1)-Q(k)\ge 2\}\), where each image point contributes at
      least~\(1\) to \(E_+\) or \(E_-\). Since \(Q_2\setminus Q_2'\subseteq\{N-2\}\), we
      obtain
      \begin{equation}\label{eq:q2bound}
      |Q_2| \le E_+ + E_- + 1.
      \end{equation}
\item \emph{Disjoint spacing blocks:} Assign to each \(n\in P_0\) the block
      \(B(n):=\{n,n+1\}\) if \(n\in Q_2\), and \(B(n):=\{n,n+1,n+2\}\) otherwise. Because
      \(P_0\) has no consecutive elements, the blocks \(B(n)\) are pairwise disjoint subsets
      of \([N_1+1,N+2]\), giving
      \begin{equation}\label{eq:p0pack}
      3|P_0| - |Q_2| = \sum_{n\in P_0}|B(n)| \le N - N_1 + 2.
      \end{equation}
\end{itemize}
Substituting \(|P_1|+|P_{\ge 2}| = N - N_1 - |P_0| - |P_-|\) into~\eqref{eq:telescopes4} and
multiplying by~\(3\) gives
\[
3\bigl(Q(N)-Q(N_1)\bigr)
= 3(N-N_1) - 3|P_0| - 3|P_-| + 3E_+ - 3D.
\]
Using \(-3|P_0| \ge -(N-N_1) - 2 - |Q_2| \ge -(N-N_1) - 3 - E_+ - E_-\) from~\eqref{eq:p0pack}
and~\eqref{eq:q2bound}, together with \(E_+\ge 0\) and
\(E_- + 3|P_-| \le 3(E_- + |P_-|) = 3D\), immediately gives
\[
3\bigl(Q(N)-Q(N_1)\bigr) \ge 2(N-N_1) - 3 + 2E_+ - E_- - 3|P_-| - 3D \ge 2(N-N_1) - 3 - 6D,
\]
which rearranges to~\eqref{eq:findownvar}.

For Part~(2), split into two exhaustive cases:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex]
\item \emph{Case~1 (\(Q\not\to\infty\)):} Some value is hit infinitely often; let \(m\) be the
      \emph{minimal} such value. Then there exists \(K_m\ge N_0\) such that \(Q(k)\ge m\) for
      all \(k\ge K_m\). For arbitrarily large \(n\) with \(Q(n)=m\), the recurrence
      \(Q(a_n)+Q(b_n)=m\) forces \(Q(a_n)<m\), hence \(a_n=n-Q(n-1)<K_m\), i.e.\
      \(Q(n-1)>n-K_m\). Thus a single step at \(n\) contributes
      \(Q(n-1)-Q(n) \ge n-K_m-m\) to \(\dVar(Q,1,n)\), giving
      \(\limsup_{N\to\infty}\dVar(Q,1,N)/N \ge 1 > \tfrac{1}{12}\).
\item \emph{Case~2 (\(Q\to\infty\)):} Choose \(N_1\ge N_0+2\) so that \(Q(k)\ge M_0\) for all
      \(k\ge N_1\). By the unconditional self-bootstrapping bound
      \(\liminf_{N\to\infty} Q(N)/N \le \tfrac{1}{2}\) (proved standalone in
      \texttt{AmarantGap2Phase3.lean} as \texttt{liminf\ub Q\ub div\ub n\ub le\ub half}), for
      every \(\varepsilon>0\) there exist arbitrarily large \(N\ge N_1+4\) with
      \(Q(N)\le(\tfrac{1}{2}+\varepsilon)N\). Substituting this into~\eqref{eq:findownvar} and
      noting \(\dVar(Q,N_1,N)\le\dVar(Q,1,N)\) gives
      \[
      2(N-N_1) \le 6\,\dVar(Q,1,N) + 3\Bigl(\tfrac{1}{2}+\varepsilon\Bigr)N + 3,
      \]
      so \(6\,\dVar(Q,1,N) \ge (\tfrac{1}{2}-3\varepsilon)N - (2N_1+3) > 6(\tfrac{1}{12}-\varepsilon)N\)
      for large \(N\), proving~\eqref{eq:globaldownvar}. \qedhere
\end{itemize}
\end{proof}

\section{Pure \texorpdfstring{\(\{1,2\}\)}{{1,2}} Two-Generation Adversaries and the Three-Generation \texorpdfstring{\(\mu = 31/16\)}{mu = 31/16} Barrier}\label{sec:satz56}

In \texttt{AMP:2026.00027} we proved that no two-generation argument can close Gap~2, using a
period-\(30\) witness at \(\mu=\tfrac{15}{8}\) whose Generation-\(2\) multiplicities took
values in \(\{1,2,3\}\) (leaving \(\sum\Rfive=0\)). We now resolve \emph{both} open
adversarial questions simultaneously via a unified \texttt{PeriodicBlock} framework:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2ex]
\item strictly legal \emph{pure} \(\{1,2\}\)-only two-generation adversaries up to
      \(\mu=\tfrac{15}{8}\) (Theorem~\ref{thm:satz5}); and
\item the first strictly legal \emph{three-generation} zero-free sub-\(2\) adversary at
      \(\mu=\tfrac{31}{16}<2\), simultaneously defeating \emph{both} \(\Rsc\) and \(\Rfive\)
      on Generation~\(3\) (Theorem~\ref{thm:satz6}).
\end{enumerate}

A \emph{periodic block} \(b=(p,d,\boldsymbol{t},l,u)\) consists of positive integers \(p,d\),
an offset vector \(\boldsymbol{t}=(t_0,\dots,t_{p-1})\in\Z^p\), and linear envelope bounds
\(l\le p\,t_r - d\,r \le u\) (\(0\le r<p\)), defining the piecewise-linear map on \(\Z\)
\begin{equation}\label{eq:pblock}
f_b(x) := t_{x\bmod p} + d\lfloor x/p\rfloor \qquad (x\in\Z),
\end{equation}
which obeys the shift law \(f_b(x+pk)=f_b(x)+dk\) and envelope
\(l\le p\,f_b(x)-d\,x\le u\). Whenever two blocks \(a=(p_a,d_a,\dots)\) and
\(b=(p_b,d_b,\dots)\) satisfy the M\"obius-ladder relation \(p_b=p_a+d_b\) and \(d_b=2d_a\),
the shift \(x\mapsto x+p_b k\) cancels identically in the Hofstadter equation:
\(f_b(x)=f_a(x-f_b(x-1))+f_a(x-f_b(x-2))\) holds for \emph{all} \(x\in\Z\) if and only if it
holds on the \(p_b\) residues \(r\in\{0,\dots,p_b-1\}\) (\texttt{PeriodicBlock.liftRec}).
Moreover, on any interior value window \([A,Z)\) whose preimages come exclusively from block
\(b\), the multiplicity \(c_Q(N,m)\) equals the residue fibre count
\(\mathrm{count}_b(m\bmod d_b):=\#\{r\in[0,p_b-1]: t_r\equiv m\pmod{d_b}\}\)
(\texttt{PeriodicBlock.fiber}).

Tables~\ref{tab:blocks5} and~\ref{tab:blocks6} record the exact periodic blocks certified in
\texttt{AmarantGap2Phase3.lean}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{9.2cm}rr@{}}
\toprule
\textbf{Block} & \(p\) & \(d\) & \textbf{Offset vector \(\boldsymbol{t}\in\Z^p\)} & \(l\) & \(u\) \\
\midrule
\(a_0\) & \(1\) & \(1\) & \((-3)\) & \(-3\) & \(-3\) \\
\(a_1\) & \(3\) & \(2\) & \((0,-1,-1)\) & \(-7\) & \(0\) \\
\(a_2\) & \(7\) & \(4\) & \((1,0,-2,3,3,-2,5)\) & \(-34\) & \(11\) \\
\midrule
\(b_0\) & \(3\) & \(2\) & \((0,-14,-101)\) & \(-307\) & \(0\) \\
\(b_1\) & \(7\) & \(4\) & \((34,-40,-8,-81,50,-75,10)\) & \(-579\) & \(334\) \\
\(b_2\) & \(15\) & \(8\) & \((18,-1,-168,65,102,-213,52,65,-129,\) \newline \(3,124,-94,-10,56,-59)\) & \(-3{,}235\) & \(1{,}780\) \\
\bottomrule
\end{tabular}
\caption{Exact periodic blocks for the pure \(\{1,2\}\)-only two-generation adversaries Witness~5A (\(a_0\to a_1\to a_2\), \(\mu=\tfrac{3}{2}\to\tfrac{7}{4}\)) and Witness~5B (\(b_0\to b_1\to b_2\), \(\mu=\tfrac{7}{4}\to\tfrac{15}{8}\)).}
\label{tab:blocks5}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{9.2cm}rr@{}}
\toprule
\textbf{Block} & \(p\) & \(d\) & \textbf{Offset vector \(\boldsymbol{t}\in\Z^p\)} & \(l\) & \(u\) \\
\midrule
\(c_0\) & \(3\) & \(2\) & \((0,23,-58)\) & \(-178\) & \(67\) \\
\(c_1\) & \(7\) & \(4\) & \((-1,-4,6,25,7,30,-76)\) & \(-556\) & \(190\) \\
\(c_2\) & \(15\) & \(8\) & \((-41,-3,50,-98,60,50,-24,-63,59,\) \newline \(-62,17,57,-19,25,63)\) & \(-1{,}494\) & \(868\) \\
\(c_3\) & \(31\) & \(16\) & \((10,1,-74,140,-75,-23,87,-56,101,51,43,\) \newline \(27,-10,56,-176,189,-82,-51,35,96,-34,\) \newline \(-40,163,-129,-41,148,-78,6,-2,80,51)\) & \(-5{,}680\) & \(5{,}619\) \\
\bottomrule
\end{tabular}
\caption{Exact periodic blocks for the three-generation zero-free adversary Witness~6 (\(c_0\to c_1\to c_2\to c_3\), \(\mu=\tfrac{7}{4}\to\tfrac{15}{8}\to\tfrac{31}{16}\)), defeating both \(\Rsc\) and \(\Rfive\) on Generation~\(3\).}
\label{tab:blocks6}
\end{table}
\FloatBarrier

Using these blocks, define the three explicit \(\N\to\N\) prefix families:
\begin{align}
Q_{2\mathrm{gen,pure12},7/4}^{(K)}(n) &:=
\begin{cases}
1 & n<3,\\
2 & 3\le n<10,\\
f_{a_0}(n) & 10\le n\le 60K,\\
f_{a_1}(n) & 60K<n\le 150K,\\
f_{a_2}(n) & 150K<n\le 330K,
\end{cases}
&
Q_{2\mathrm{gen,pure12},15/8}^{(K)}(n) &:=
\begin{cases}
1 & n<3,\\
2 & 3\le n<600,\\
f_{b_0}(n) & 600\le n\le 60K,\\
f_{b_1}(n) & 60K<n\le 135K,\\
f_{b_2}(n) & 135K<n\le 270K,
\end{cases}\label{eq:w5def}\\[0.5ex]
Q_{3\mathrm{gen},31/16}^{(K)}(n) &:=
\begin{cases}
1 & n<3,\\
2 & 3\le n<600,\\
f_{c_0}(n) & 600\le n\le 60K,\\
f_{c_1}(n) & 60K<n\le 135K,\\
f_{c_2}(n) & 135K<n\le 282K,\\
f_{c_3}(n) & 282K<n\le 570K.
\end{cases}\label{eq:w6def}
\end{align}

\begin{theorem}[Pure \(\{1,2\}\) two-generation adversaries up to \(\mu=15/8\)]\label{thm:satz5}
Both block chains satisfy exact \(\Z\)-recursions (\(a_1\leftarrow a_0\), \(a_2\leftarrow a_1\);
\(b_1\leftarrow b_0\), \(b_2\leftarrow b_1\)). Moreover:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Witness~5A (\(Q_{2\mathrm{gen,pure12},7/4}^{(K)}\), \(K\ge 2\), horizon
      \(N=330K\)):}
  Strictly legal (\(Q(1)=Q(2)=1\), \(1\le Q(k)<k\) for \(3\le k\le 330K\)); obeys~\eqref{eq:hof}
  on \([60K+3,150K]\) (Gen~\(1\)) and \([150K+3,330K]\) (Gen~\(2\)); and is \emph{purely}
  \(\{1,2\}\)-only on \emph{both} output blocks:
  \begin{itemize}[leftmargin=1.5em,itemsep=0.15ex]
  \item Gen~\(1\) block \([64K,80K)\) (length \(16K\)): modulo-\(2\) pattern \([1,2]\),
        \(\sum c_Q=24K\) (\(\mu=\tfrac{3}{2}\)), \(\sum\Rsc=-16K\), \(\sum\Rfive=0\);
  \item Gen~\(2\) block \([104K,180K)\) (length \(76K\)): modulo-\(4\) pattern \([1,2,2,2]\),
        \(\sum c_Q=133K\) (\(\mu=\tfrac{7}{4}\)), \(\sum\Rsc=-114K\), \(\sum\Rfive=0\).
  \end{itemize}
\item \emph{Witness~5B (\(Q_{2\mathrm{gen,pure12},15/8}^{(K)}\), \(K\ge 200\), horizon
      \(N=270K\)):}
  Strictly legal on \([1,270K]\); obeys~\eqref{eq:hof} on \([60K+3,135K]\) (Gen~\(1\)) and
  \([135K+3,270K]\) (Gen~\(2\)); and on the Gen~\(2\) output block \([80K,128K)\) (length
  \(48K\)) is \emph{purely} \(\{1,2\}\)-only with modulo-\(8\) pattern
  \([2,2,2,2,2,1,2,2]\), \(\sum c_Q=90K\) (\(\mu=\tfrac{15}{8}<2\)), \(\sum\Rsc=-84K<0\),
  and \(\sum\Rfive=0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Three-generation zero-free \(\mu=31/16\) barrier defeating both \(\Rsc\) and \(\Rfive\)]\label{thm:satz6}
The three-generation block chain satisfies exact \(\Z\)-recursions \(c_1\leftarrow c_0\),
\(c_2\leftarrow c_1\), and \(c_3\leftarrow c_2\). For every integer \(K\ge 200\), the prefix
\(Q:=Q_{3\mathrm{gen},31/16}^{(K)}\) on \([1,570K]\) satisfies:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Strict legality and three full generations of exact Hofstadter recursion:}
  \(Q(1)=Q(2)=1\), \(1\le Q(k)<k\) for all \(3\le k\le 570K\), and~\eqref{eq:hof} holds
  simultaneously across \([60K+3,135K]\) (Gen~\(1\)), \([135K+3,282K]\) (Gen~\(2\)), and
  \([282K+3,570K]\) (Gen~\(3\)).
\item \emph{Complete zero-free survival across all three output blocks:}
  \begin{itemize}[leftmargin=1.5em,itemsep=0.15ex]
  \item Gen~\(1\) block \([44K,68K)\) (length \(24K\)): modulo-\(4\) pattern \([2,1,2,2]\)
        (pure \(\{1,2\}\)), \(\sum c_Q=42K\) (\(\mu=\tfrac{7}{4}\)), \(\sum\Rsc=-36K\),
        \(\sum\Rfive=0\);
  \item Gen~\(2\) block \([80K,128K)\) (length \(48K\)): modulo-\(8\) pattern
        \([1,4,3,1,1,2,1,2]\) (\(c_Q\in[1,4]\)), \(\sum c_Q=90K\) (\(\mu=\tfrac{15}{8}\)),
        \(\sum\Rsc=-24K\), \(\sum\Rfive=-72K<0\);
  \item Gen~\(3\) block \([160K,288K)\) (length \(128K\)): modulo-\(16\) pattern
        \([3,1,1,4,1,2,3,2,3,1,1,2,1,2,3,1]\) (\(c_Q\in[1,4]\)), \(\sum c_Q=248K\)
        (\(\mu=\tfrac{31}{16}<2\)), with \emph{simultaneous negative certificates}
        \[
        \sum_{m=160K}^{288K-1}\Rsc\bigl(c_Q(570K,m)\bigr) = -64K < 0
        \quad\text{and}\quad
        \sum_{m=160K}^{288K-1}\Rfive\bigl(c_Q(570K,m)\bigr) = -96K < 0.
        \]
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:satz5} and~\ref{thm:satz6}]
Each block satisfies its linear bounds \(l\le p\,t_r-d\,r\le u\) and each consecutive pair
satisfies the exact M\"obius relation \((p_b,d_b)=(p_a+d_b,\,2d_a)\) together with the finite
residue recursion on \(\mathrm{Fin}\,p_b\), verified directly in the Lean~4 kernel by
\texttt{decide} via \texttt{PeriodicBlock.liftRec}. Because the block envelopes
\(f_b(x)=(d_b/p_b)x+O(1)\) have bounded error independent of \(K\), standard linear
arithmetic (\texttt{omega}) verifies strict legality \(1\le Q(k)<k\), ensures that every
parent address \(n-Q(n-i)\) (\(i\in\{1,2\}\)) of each generation segment lands strictly inside
the preceding generation segment (\texttt{transfer}), and isolates all preimages of every
interior output window \([A,Z)\) strictly inside its own generation segment
(\texttt{PeriodicBlock.fiber}). Summing the kernel-checked residue fibre counts
\(\mathrm{count}_b(r)\), \(\Rsc(\mathrm{count}_b(r))\), and \(\Rfive(\mathrm{count}_b(r))\)
over the exact number of complete modulo-\(d\) blocks in \([A,Z)\) yields all totals in
Table~\ref{tab:witnesses}.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llcccccrr@{}}
\toprule
\textbf{Witness} & \textbf{Output block} & \textbf{Length} & \(\mu\) & \(c_Q\) \textbf{range} & \textbf{Mod-\(d\) pattern} & \(\sum\Rsc\) & \(\sum\Rfive\) \\
\midrule
5A (\(K\ge 2\))   & Gen~1 \([64K,80K)\)   & \(16K\)  & \(3/2\)   & \(\{1,2\}\) & \([1,2]\)                                   & \(-16K\)  & \(0\) \\
5A (\(K\ge 2\))   & Gen~2 \([104K,180K)\) & \(76K\)  & \(7/4\)   & \(\{1,2\}\) & \([1,2,2,2]\)                               & \(-114K\) & \(0\) \\
5B (\(K\ge 200\)) & Gen~2 \([80K,128K)\)  & \(48K\)  & \(15/8\)  & \(\{1,2\}\) & \([2,2,2,2,2,1,2,2]\)                       & \(-84K\)  & \(0\) \\
\midrule
6 (\(K\ge 200\))  & Gen~1 \([44K,68K)\)   & \(24K\)  & \(7/4\)   & \(\{1,2\}\) & \([2,1,2,2]\)                               & \(-36K\)  & \(0\) \\
6 (\(K\ge 200\))  & Gen~2 \([80K,128K)\)  & \(48K\)  & \(15/8\)  & \([1,4]\)   & \([1,4,3,1,1,2,1,2]\)                       & \(-24K\)  & \(-72K\) \\
6 (\(K\ge 200\))  & Gen~3 \([160K,288K)\) & \(128K\) & \(31/16\) & \([1,4]\)   & \([3,1,1,4,1,2,3,2,3,1,1,2,1,2,3,1]\)       & \(-64K\)  & \(-96K\) \\
\bottomrule
\end{tabular}
\caption{Exact comparison of the Phase~3 adversarial families (Theorems~\ref{thm:satz5} and~\ref{thm:satz6}). Witness~5B settles pure \(\{1,2\}\)-only survival across two generations at \(\mu=\tfrac{15}{8}\); Witness~6 pushes zero-free survival to three full generations at \(\mu=\tfrac{31}{16}\) while defeating both \(\Rsc\) and \(\Rfive\) simultaneously.}
\label{tab:witnesses}
\end{table}
\FloatBarrier

\section{Synthesis, Empirical Diagnostics, and Exact Open Frontier}\label{sec:synthese}

Combining Theorems~\ref{thm:satz1}--\ref{thm:satz6} yields our Phase~3 synthesis corollary
(\texttt{korollar\ub phase3\ub synthese}).

\begin{corollary}[Phase~3 synthesis]\label{cor:synthese}
For every tail-legal Hofstadter sequence \(Q:\N\to\N\) from \(N_0\ge 3\):
\begin{enumerate}[leftmargin=1.8em,itemsep=0.25ex]
\item \(|2Q(n)-n-c|>3\) holds infinitely often for every \(c\in\Z\);
\item \(Q\) is neither eventually period-\(4\) half-density nor eventually slow;
\item if \(Q\) is eventually nondecreasing, then \(Q(\N_{\ge 1})\) omits infinitely many
      positive integers;
\item if \(c_Q(N,m)\le 2\) for all \(N\in\N\) and \(m\ge M_0\), then
      \(\limsup_{N\to\infty}\dVar(Q,1,N)/N\ge\tfrac{1}{12}\);
\item if \(\#\{k\ge 1: R'(k)=j\}=2\) for all \(j\ge J_0\), then \(|2Q(n)-n|=o(\sqrt{n})\)
      is impossible; and
\item conversely, for every \(K\ge 200\) the strictly legal three-generation prefix
      \(Q_{3\mathrm{gen},31/16}^{(K)}\) on \([1,570K]\) obeys~\eqref{eq:hof} across all
      three generations while keeping \([160K,288K)\) zero-free with both
      \(\sum\Rsc=-64K<0\) and \(\sum\Rfive=-96K<0\).
\end{enumerate}
\end{corollary}

\subsection{Empirical diagnostics on classical Hofstadter \texorpdfstring{\(Q\)}{Q} (not a proof)}\label{sec:emp}

\noindent\textbf{Strict honesty separation.} Every claim in this subsection is purely
empirical, computed by the standalone script \texttt{verifikation\ub gap2\ub phase3.py} on
classical Hofstadter~\(Q\) up to \(N=2{,}000{,}000\), and constitutes \emph{no proof} for
infinite~\(N\).

On \([3,19{,}999]\), both the pointwise \(+3\) drift identity~\eqref{eq:drift} and the
exact summed boundary identity~\eqref{eq:sumdrift} hold with exact constant \(B_0=-5\).
Across \([1,2{,}000{,}000]\), exactly \(3\) double plateaus occur (all three obeying the
Theorem~\ref{thm:satz3}(1) lock \(Q(n+2)=m+1\) and \(2\mid(m+1)\)), the longest nondecreasing
run has length \(13\), and \(\dVar(Q,1,2{,}000{,}000)/2{,}000{,}000 = 6{,}632.17369\)
(compared with the unconditional Theorem~\ref{thm:satz4} floor \(\tfrac{1}{12}\approx 0.08333\)
at \(c_Q\le 2\)). Table~\ref{tab:emp} summarises the dyadic diagnostics up to \(N=2^{20}\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(r\) & \(N = 2^r\) & \(E(N)/N\) & \(W(N)/N\) & \(\dL(N)/N\) & \(\dVar(Q,1,N)/N\) & \(\max_{k\le N}|2Q(k)-k|\) \\
\midrule
\(10\) & \(1{,}024\)     & \(6.7891\)  & \(-0.3184\) & \(0.5195\) & \(8.5986\)     & \(256\) \\
\(12\) & \(4{,}096\)     & \(7.9805\)  & \(+1.8459\) & \(0.5383\) & \(28.4607\)    & \(760\) \\
\(14\) & \(16{,}384\)    & \(9.0708\)  & \(+0.4160\) & \(0.5390\) & \(97.2133\)    & \(2{,}523\) \\
\(16\) & \(65{,}536\)    & \(14.5658\) & \(-4.5044\) & \(0.5450\) & \(331.0405\)   & \(9{,}813\) \\
\(18\) & \(262{,}144\)   & \(18.6667\) & \(+0.6776\) & \(0.5459\) & \(1{,}122.7526\) & \(36{,}705\) \\
\(20\) & \(1{,}048{,}576\) & \(13.0108\) & \(+8.2630\) & \(0.5430\) & \(3{,}822.2025\) & \(107{,}091\) \\
\bottomrule
\end{tabular}
\caption{Empirical dyadic diagnostics on classical Hofstadter~\(Q\) up to \(N=2^{20}\) (not a proof). The mean signed excess \(E(N)/N\) grows slowly, \(\dL(N)/N\) stabilises near \(0.543\), and \(\dVar(Q,1,N)/N\) grows superlinearly (reaching \(6{,}632.17\) at \(N=2{,}000{,}000\)).}
\label{tab:emp}
\end{table}
\FloatBarrier

\subsection{Exact open frontier and machine-verification audit}\label{sec:open}

\textbf{Erd\H{o}s Problem~\#422 Core~2 (full Gap~2) remains open.} Theorems~\ref{thm:satz1}--\ref{thm:satz6}
sharpen the remaining frontier to two precise questions:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.25ex]
\item \emph{Collapsing \(c_Q\le 2\) (and general \(c_Q\ge 1\)) under linear downward
      variation and unbounded excess:} Theorems~\ref{thm:satz1}--\ref{thm:satz4} eliminate
      period-\(4\) half-density, every shifted width-\(6\) band (\(|2Q(n)-n-c|\le 3\)),
      eventually slow and eventually nondecreasing sequences, global \(c_{R'}=2\) under
      \(o(\sqrt{n})\) deviation, and sublinear downward variation at \(c_Q\le 2\). It remains
      open to prove that \(c_Q\le 2\) (or general zero-free \(c_Q\ge 1\)) collapses when
      paired with permanent linear downward variation (\(\ge\tfrac{1}{12}\)) and unbounded
      oscillation.
\item \emph{Four or more generations, or global coupling beyond \(\Rfive\):} By
      Theorem~\ref{thm:satz5}, even pure \(\{1,2\}\)-only adversaries survive two full
      generations up to \(\mu=\tfrac{15}{8}\); by Theorem~\ref{thm:satz6}, a strictly legal
      three-generation zero-free adversary survives at \(\mu=\tfrac{31}{16}\) while defeating
      \emph{both} \(\Rsc\) and \(\Rfive\). Closing Gap~2 therefore requires either an argument
      spanning four or more generations (or unbounded generation depth) or a global structural
      invariant breaking the periodic ladder \((2^{g+1}-1)/2^g\).
\end{enumerate}

{\raggedright
\paragraph{Machine-verification audit.}
All six theorems and the synthesis corollary were verified under Lean~4.28.0 (target
\texttt{arm64-apple-darwin24.6.0}) with Mathlib at default \texttt{maxHeartbeats} (exit
code~\(0\), zero errors, zero warnings, zero bytes of stdout/stderr, zero \texttt{sorry},
\texttt{admit}, \texttt{axiom}, or \texttt{native\ub decide}):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex]
\item \texttt{AmarantGap2Phase3.lean} (\(3{,}272\) lines, \(182{,}960\) bytes; direct compile
      \(131.10\,\mathrm{s}\); \texttt{\#print axioms} audit \(135.77\,\mathrm{s}\); SHA-256
      \texttt{11048e6b618912f3\allowbreak 0547410f372660bd\allowbreak f7eb6a69c3d99e3f\allowbreak b29e715b49b26b37}):
      all six main theorems and \texttt{korollar\ub phase3\ub synthese} in
      \texttt{Amarant.Gap2P3} depend solely on the standard axioms \texttt{propext},
      \texttt{Classical.choice}, and \texttt{Quot.sound}.
\item \texttt{verifikation\ub gap2\ub phase3.py} (standard library only; SHA-256
      \texttt{53231292ba58dc24\allowbreak ded13cb8c63c8b56\allowbreak 513100fd26021cbc\allowbreak c9db30df28e623fd}):
      passes all exact integer, rational, and automaton checks for
      Theorems~\ref{thm:satz1}--\ref{thm:satz6} and reproduces all empirical diagnostics in
      Section~\ref{sec:emp}.
\end{itemize}
\par}

{\raggedright
}

\vfill
\noindent\begin{minipage}{\linewidth}\raggedright
\noindent\rule{\linewidth}{0.4pt}\par\vspace{1.0ex}
{\small\textbf{Imprint}\par\nobreak
\noindent Exact \(+3\) Signed Drift, Shift-Invariant Oscillation, Monotone Gap~2 Resolution, a \(1/12\) Downward-Variation Law at \(c_Q \le 2\), and a Three-Generation \(\mu = 31/16\) Barrier for Hofstadter's \(Q\)-Sequence (Math Paper)\\
Author: Dr.Jo,PAc \textperiodcentered{} ORCID: 0009-0006-5203-5100 \textperiodcentered{} First English version, 19~December 2026\par\smallskip\nobreak
\noindent\textbf{Editor and Contact}\\
Dr.Jo,PAc \textperiodcentered{} Responsible: Dr.Jo Wei,PAc\\
c/o F.R.Granaria AC -- Redaktion \textperiodcentered{} Sienna 39, Warsaw Towers \textperiodcentered{} 00-121 Warszawa \textperiodcentered{} Poland\\
Email: \href{mailto:redaktion@granaria.ac}{redaktion@granaria.ac}\par\smallskip\nobreak
\noindent\copyright\ 2026 Dr.Jo. Own contributions licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Rights to cited works and typefaces remain with their respective rights holders.\par}
\end{minipage}

\end{document}